\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo}
\usepackage[margin=29mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{18,67,96}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={On the density of good integers},
  pdfauthor={Guoqing Wang and Xiangneng Zeng}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\G}{\mathcal G}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries On the density of good integers\par}
\bigskip
{\large Guoqing Wang \quad and \quad Xiangneng Zeng\par}
\end{center}

\begin{abstract}
A positive integer $n$ is called good if every finite interval of consecutive
positive integers containing $n$ has a member coprime to all the others. In 1980,
Erd\H os and Graham asked whether the good integers have a natural density.
We answer their question affirmatively and show that, for some $0<\delta<1$
and every fixed $A>0$, the number of good integers up to $x$ is
$\delta x+O_A(x/(\log x)^A)$.
\end{abstract}

\section{Introduction}
Throughout, an interval is a finite set of consecutive positive integers,
and its length is its cardinality. Call an interval \emph{bad} if each of its
members has a common factor greater than one with some other member.
Such intervals are also known as \emph{stapled sequences}. For example,
$[2184,2200]$ is bad, as are all its translates by nonnegative multiples of
$30030$ \cite[p.~12]{BB}.

A positive integer is \emph{good} if it lies in no bad interval. For instance,
every prime is good. Indeed, if $[a,b]$ contains a prime, it contains the
largest prime at most $b$. By Bertrand's postulate this prime exceeds $b/2$,
so it is coprime to every other member of $[a,b]$.

Let $\G$ denote the set of good integers and put $G(x)=\#(\G\cap[1,x])$.
In 1965, Erd\H os \cite[Section~III]{E} called goodness property $P$ and
proved that $\G$ has positive lower density. He pointed out that his
argument did not control bad intervals of length greater than $\log x$.
In their 1980 monograph, Erd\H os and Graham \cite[p.~97]{EG} asked the
following question.

\medskip
\noindent\textbf{Question.} \emph{Does the set of good integers have a natural density?}
\medskip

We answer this question affirmatively in the following quantitative form.

\begin{theorem}\label{thm:main}
There exists a constant $0<\delta<1$ such that, for every fixed $A>0$,
\[
 G(x)=\delta x+O_A\!\left(\frac{x}{(\log x)^A}\right).
\]
\end{theorem}

Call an integer $y$-rough if all its prime factors are at least $y$.
A $y$-rough member of an interval of length at most $y$ is coprime to every
other member, since each nonzero difference has absolute value less than $y$.

Gafni and Tao \cite[Theorem~1.1]{GT} proved that almost every gap between
consecutive primes contains an integer whose least prime factor is at
least the length of the gap. A shorter interval inside the gap may miss
all such integers. For example, the consecutive primes $2179$ and $2203$
enclose the two $24$-rough integers $2183=37\cdot59$ and $2201=31\cdot71$,
yet $[2184,2200]$ is bad.

For any fixed bound on the length, the bad intervals repeat periodically.
To handle all longer intervals containing $n$, we look on each side of
$n$ for integers with large least prime factor. A single such integer
can serve a whole range of lengths. We cover all lengths above a logarithmic
threshold by combining a moment estimate of Gafni and Tao \cite{GT}
with short-interval results of Matom\"aki \cite{M} and Jia \cite{J}.

\newpage
\section{Proof of Theorem~\ref{thm:main}}
We first bound the number of integers that lie in long bad intervals.

\begin{lemma}\label{lem:long}
Let $X$ be a sufficiently large integer and put $K=\lfloor(\log X)/4\rfloor$.
For every fixed $A>0$, at most $O_A(X/(\log X)^A)$ integers $n\in(X,2X]$
lie in a bad interval of length at least $K$.
\end{lemma}

\begin{proof}
Write $L=\log X$ and set
\[
 H=\lfloor L^{1/2}\rfloor,\qquad z=\exp(L^{1/8}),\qquad
 m=\lceil L^{A+3}\rceil,\qquad D=\lceil X^{1/10}\rceil .
\]
For $s\in\{H,m,D\}$, consider the intervals
\[
 I_s^-(n)=[n-s,n-1],\qquad I_s^+(n)=[n+1,n+s].
\]
We show that, apart from $O_A(XL^{-A})$ choices of $n$, both intervals
contain a $z$-rough integer when $s=H$, an $X^{1/8}$-rough integer when
$s=m$, and a prime when $s=D$.

Let $N(t)$ count the $z$-rough integers in $(t,t+H]$. Choose a fixed even
integer $r>8A$. By Gafni and Tao \cite[Lemma~3.1]{GT} with
$\alpha=1/2$ and $\beta=1/8$,
\[
 \frac1X\int_X^{2X}|N(t)-R|^r\,dt\ll_r H^{r/2+o(1)},
 \qquad R=H\prod_{p<z}\left(1-\frac1p\right)\asymp L^{3/8},
\]
where the last estimate follows from Mertens' theorem. Therefore
\[
 \operatorname{meas}\{t\in[X,2X]:N(t)=0\}
 \ll_r XH^{r/2+o(1)}R^{-r}\ll XL^{-r/8+o(1)}.
\]
Since $r>8A$, this is $O_A(XL^{-A})$. We take $t=n-H-1$ and $t=n$ for the two intervals of length $H$.

Next apply Matom\"aki \cite[Theorem~1.1]{M} at scale $2X$ with
$h=m/\log(2X)$. For large $X$ we have $2\le h\le (2X)^{1/100}$.
Except for a set of $t\in(X,2X]$ of measure $O(X/h)$, the interval
$(t-m,t]$ contains an integer with at most two prime factors, each
exceeding $(2X)^{1/8}$. Here $X/h\ll XL^{-A-2}$. Take $t=n-1$ and $t=n+m$.

Finally, fix a sufficiently small $\varepsilon\in(0,1/20)$ and a
sufficiently large $B>A$. By Jia \cite[p.~21]{J}, for all but
$O_B(XL^{-B})$ integers $u\in(X,2X)$, the interval
$(u,u+u^{1/20+\varepsilon})$ contains a prime. Since $(2X)^{1/20+\varepsilon}<D$
for large $X$, we may take $u=n-D-1$ and $u=n$.

In the first two estimates the counts are constant on each unit interval
$[j,j+1)$, since $H$ and $m$ are integers. Thus the exceptional measures
bound the numbers of exceptional integer arguments, up to endpoints.
All six shifts together cost $O(H+m+D+1)$ boundary cases, which are
absorbed in $O_A(XL^{-A})$.

Any interval of length $\ell\ge2s$ containing $n$ includes $I_s^-(n)$ or
$I_s^+(n)$. For large $X$,
\[
 2H\le K,\qquad 2m\le z,\qquad 2D\le X^{1/8}.
\]
Consequently, for every nonexceptional $n$, an interval containing $n$
has a $z$-rough member if $K\le\ell\le z$, an $X^{1/8}$-rough member
if $z<\ell\le X^{1/8}$, and a prime if $\ell>X^{1/8}$.
In each case the interval cannot be bad.
\end{proof}

\newpage
\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $k\ge2$ let $\G_k$ consist of the integers lying in no bad interval
of length less than $k$, and put $M_k=\prod_{p\le k}p$.
For $n\ge k$, membership in $\G_k$ depends only on $n\bmod M_k$.
Indeed, a prime dividing two distinct terms $n+i$ and $n+j$ in such
an interval divides $i-j$, where $0<|i-j|<k$.
Writing $\delta_k$ for the proportion of allowed residues, we have
\begin{equation}\label{eq:period}
 \#(\G_k\cap(X,2X])=\delta_kX+O(M_k+k).
\end{equation}
Since $\G_{k+1}\subseteq\G_k$, the numbers $\delta_k$ decrease to a limit
$\delta$.

Take $K$ as in Lemma~\ref{lem:long}. The prime number theorem gives
$M_{2K}=X^{1/2+o(1)}$. Every member of $\G_K\setminus\G_{2K}$ lies in a bad
interval of length at least $K$. Hence Lemma~\ref{lem:long} and
\eqref{eq:period} give $0\le\delta_K-\delta_{2K}\ll_A(\log X)^{-A}$.
Choosing $X=\lceil e^{4k}\rceil$ gives $K=k$ for every large integer $k$.
It follows that
\[
 0\le\delta_k-\delta
 =\sum_{j\ge0}(\delta_{2^jk}-\delta_{2^{j+1}k})
 \ll_A\sum_{j\ge0}(2^jk)^{-A}\ll_A k^{-A}.
\]
Applying Lemma~\ref{lem:long} to $\G_K\setminus\G$ and using
\eqref{eq:period} again yields
\[
 G(2X)-G(X)=\delta X+O_A\!\left(\frac{X}{(\log X)^A}\right).
\]
This also holds for real $X$ by rounding. Summing over
$X=x/2,x/4,\ldots$ down to $X\ge\sqrt x$ and counting the remaining
$O(\sqrt x)$ integers trivially proves the asymptotic formula.

Finally, every residue coprime to $M_k$ is allowed, so Mertens' theorem gives
$\delta_k\ge\prod_{p\le k}(1-1/p)\gg1/\log k$. Taking $A=1$ in the estimate
for $\delta_k-\delta$ shows that $\delta>0$. The translates of $[2184,2200]$
give $\delta\le1-17/30030<1$.
\end{proof}

\section*{Declaration of generative AI and AI-assisted technologies}
The authors used a large language model during the preparation of this manuscript for assistance with mathematical exploration, checking arguments, organization and language editing.
The authors are responsible for the mathematical statements, proofs, references and final text.

\medskip
{\small\raggedright
\noindent\textsc{Guoqing Wang}\\
School of Mathematical Sciences, Tiangong University, Tianjin 300387, P.R. China\\
\emph{E-mail address}\quad\href{mailto:gqwang1979@aliyun.com}{\texttt{gqwang1979@aliyun.com}}\par
\medskip
\noindent\textsc{Xiangneng Zeng}\\
Sino-French Institute of Nuclear Engineering and Technology, Sun Yat-Sen University,
Guangzhou 510275, P.R. China\\
\emph{E-mail address}\quad\href{mailto:zengxneng@mail.sysu.edu.cn}{\texttt{zengxneng@mail.sysu.edu.cn}}\par}
\end{document}